\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Sha}{Sha}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\disc}{disc}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Generalized Fermat's Last Theorem]{Generalized Fermat's Last Theorem\\
over number fields: an unconditional criterion\\
via a class group and an obstruction polynomial}
\author{Sahibzada Allahyar}
\address{Fastino Labs, San Francisco, California, USA}
\thanks{This research was funded by Fastino Labs.}
\date{}
\begin{document}
\begin{abstract}
We address Generalized Fermat's Last Theorem by characterizing the
number fields \(K\) for which \(x^m+y^m=z^m\) has no solution in
\(K^3\) with \(xyz\ne0\) for any integer \(m\ge3\). The cubic test
asks whether the affine curve \(B^2=A^3+16\) has ideal class number
three or nine over \(K\). For all \(m\ge4\) the test is the absence
of a root in \(K\) of one integer polynomial. Using an effective
number-field \(abc\) inequality, we construct this polynomial from
bounds on the degree and absolute discriminant. A root recovers a
solution. For \(m>(10d+5)/4\) we give a discriminant-independent
finite list of normalized solutions of degree at most \(d\), apart
from pairs of roots of unity. Finiteness of the \(2\)-primary
Tate--Shafarevich group of the auxiliary curve makes the cubic test
decidable.
\end{abstract}
\maketitle

\section{Introduction}

Over \(\Q\), Fermat's last theorem rules out solutions of
\(x^m+y^m=z^m\) with \(xyz\ne0\) for every integer \(m\ge3\)
\cite[Theorem~0.5]{Wiles}; see also Taylor and Wiles \cite{TaylorWiles}.
Over a number field the answer can turn on a single exponent.
Khawaja and Jarvis \cite[Theorem~1.1]{KJ} exclude every \(m\ge4\)
over \(\Q(\sqrt2,\sqrt3)\). Yet in its subfield \(\Q(\sqrt6)\) one has
\begin{equation}\label{eq:opening-cubic}
              (6-5\sqrt6)^3+(6+5\sqrt6)^3=18^3.
\end{equation}
As in \cite[p.~457, (1)]{KJ}, a solution of \(x^m+y^m=z^m\) in
\(K^3\) is nontrivial if \(xyz\ne0\). We ask which number fields \(K\)
admit no such solution at \emph{any} integer exponent \(m\ge3\). Denote this
property by \(\mathrm{FLT}(K)\). Clearing denominators gives the same
question over \(\mathcal O_K\); we impose no condition on the ideal
generated by the three coordinates. Write
\[
 d=[K:\Q],\qquad D=|\disc K|,\qquad S_K=K[A,B]/(B^2-A^3-16).
\]
Here \(D\) is the absolute field discriminant and \(\Cl(S_K)\) is the
ideal class group of the indicated affine curve, not of \(\mathcal O_K\).

\begin{theorem}\label{thm:main}
From \(d,D\) alone one can construct a nonzero polynomial
\(P_{d,D}\in\Z[T]\) such that \(\mathrm{FLT}(K)\) holds if and only if
both of the following conditions hold:
\begin{enumerate}
\item The group \(\Cl(S_K)\) has order three or nine.
\item The polynomial \(P_{d,D}\) has no root in \(K\).
\end{enumerate}
The first condition is equivalent to the absence of nontrivial solutions
at \(m=3\), the second to their absence for all \(m\ge4\).
One may replace \(P_{d,D}\) by \(P_{d',D'}\) for any \(d'\ge d\)
and \(D'\ge D\).

Given a defining polynomial for \(K\), one can decide both conditions.
If \(\mathrm{FLT}(K)\) fails, one can return an exponent and a
nontrivial solution.
\end{theorem}

The two parts have different dependencies. The cubic equivalence
uses the geometry of elliptic curves. The polynomial construction
uses the effective number-field \(abc\) inequality \eqref{eq:height}.
Finiteness of a
Tate--Shafarevich group enters only to prove that the cubic decision
procedure stops. The bounds give an algorithm, not a practical search.

\subsection{The question over a varying field}
Michaud-Rodgers \cite[p.~5]{MR} asks for which number fields and
which exponents Fermat's last theorem might hold. For a related
statement of the classification problem, see \cite{KStarGamer}.

An asymptotic Fermat theorem asks for the exclusion of sufficiently
large prime exponents. For example, Freitas and Siksek
\cite[Theorem~4]{FS} obtained an effective bound for each field
\(\Q(\sqrt a)\) in a family of relative natural density \(5/6\)
among squarefree integers \(a\ge2\). Such a bound leaves the small
exponents to be decided. Moreover, an exclusion of large primes is
impossible over some fields. If \(K\) contains a primitive sixth root
\(\eta\), then \(\eta^p+\eta^{-p}=1\) for every prime \(p\ge5\).
Conversely, a field admitting solutions for infinitely many prime
exponents must contain such a root (Proposition~\ref{prop:higher}).

Cassidy \cite[\S\S1--3]{Precursor} gave a conditional decision
procedure for the same question. It separates the cubic from the
higher powers, treats the roots of unity and uses successive
prime-power descents to certify rank zero. The two external results
used here also suffice for that procedure: one can apply the
finiteness theorem directly to \(Y^2=X^3-432\).

We give a different formulation of the two tests. The choice of
\(16\) in the cubic test comes from the standard three-isogeny
on \(y^2=x^3+b\): the target has constant term \(-27b\).
Taking \(b=16\) gives the Fermat model with constant term \(-432\),
and all three kernel points are rational. This accounts for the
factor of three between the two possible class numbers. The point of
passing to the auxiliary curve is to express the cubic obstruction
as an ideal class number, not to make descent possible.

For the higher powers, the polynomial is built from possible
solutions, without enumerating number fields or first deciding the
question over any of them. Its roots encode \emph{both} coordinates
over the same field, by a rational univariate representation
\cite{RUR}. This also gives the minimal forbidden subfields within
given bounds on degree and discriminant
(Corollary~\ref{cor:minimal-fields}).

\subsection{Outline of the proof}
Write \(u=x/z\) and \(v=y/z\). The height inequality bounds
\(h(u^m)\) and \(h(v^m)\) uniformly in \(m\ge4\). The same bound
then holds for every intermediate power. A coordinate of infinite
order has distinct powers, so an explicit count bounds the exponent.
Section~\ref{sec:higher} converts the resulting finite search and
the roots-of-unity exception into the polynomial \(P_{d,D}\).

At \(m=3\) the height estimate no longer gives a positive coefficient.
Section~\ref{sec:cubic} instead identifies the trivial points on the
cubic and proves the class-number criterion. In
Section~\ref{sec:descent} a point of infinite order and a strict
Selmer bound supply mutually exclusive stopping conditions.
Section~\ref{sec:decision-proof} combines the tests and recovers
a solution when either fails.

How much of the test depends on the discriminant?
Section~\ref{sec:uniformity} gives a finite list of all normalized
solutions with \([\Q(u,v):\Q]\le d\) and \(m>(10d+5)/4\), apart
from pairs of roots of unity. In contrast, a single polynomial
depending only on the degree cannot detect existence at some
\(m\ge4\), even for quartic fields.

\subsection{Height conventions and the two external results}
For \(a\in K^\times\) we use the absolute logarithmic Weil height
\cite{BG}
\[
 h(a)=\frac1d\left(\sum_{\sigma:K\hookrightarrow\mathbb C}
 \log\max(1,|\sigma(a)|)+
 \sum_{\mathfrak p}\max(0,-\ord_{\mathfrak p}a)\log\mathrm N\mathfrak p\right),
\]
where \(\mathfrak p\) ranges over finite primes, the orders are integral,
and both embeddings in a complex pair are counted. Put
\[
 r_K(t)=\frac1d\sum_{\substack{\mathfrak p:\ \ord_{\mathfrak p}t\ne0\\
                  \text{or }\ord_{\mathfrak p}(1-t)\ne0}}
                 \log\mathrm N\mathfrak p .
\]
For every number field \(K\) and \(t\in K\setminus\{0,1\}\) the
effective number-field \(abc\) inequality \cite{Height,MITABC} gives
\begin{equation}\label{eq:height}
 h(t)\le\frac54\left(r_K(t)+\frac{\log D}{d}\right)+C_d,
 \qquad C_d=2^{\,2^{25((d+3)!)^{160}}}.
\end{equation}
We use the second assertion of \cite{Height}, with
coefficient \(1+1/(n+1)\) and additive constant
\(2^{2^{((d+3)!)^{160}(n+2)^2}}\). Set \(n=3\); this parameter is
unrelated to the Fermat exponent \(m\). At a finite prime the
absolute value is \((\mathrm N\mathfrak p)^{-\ord_{\mathfrak p}a}\).
The radical counts failure to be a unit for \(t\) or \(t-1\), with a
single contribution even when both have poles.

For the corresponding estimate on powers see also Doyle and Hindes
\cite[Proposition~2.3]{DH}. To compare the two height conventions,
if \(t=u^m\) and \(1-t=v^m\), then
\[
 h(t)\le m h([u:v:1])=h([t:1-t:1])\le h(t)+\log 2 .
\]
At finite places this follows from the ultrametric inequality with
no loss; at infinite places use \(|1-t|\le 2\max(1,|t|)\).
The radical of the projective triple is \(r_K(t)\). For
Theorem~\ref{thm:main} it suffices to start with the estimate in
Lemma~\ref{lem:higher-height}. Proposition~\ref{prop:degree-only}
uses \eqref{eq:height} before that estimate is made uniform in \(m\).

The second result is the finiteness theorem
\cite[Theorem~1.1]{ShaAV}: for every abelian variety \(A\) over
a number field \(K\), the group
\[
 \Sha(A/K)=\ker\left(H^1(K,A)\longrightarrow\prod_v H^1(K_v,A)\right)
\]
is finite, where \(v\) runs over all places of \(K\).
The smooth projective model \(C\) of \(B^2=A^3+16\) is an elliptic
curve: it has discriminant \(-2^{12}3^3\ne0\) and a rational origin
at infinity. We need only finiteness of \(\Sha(C/K)[2^\infty]\).
Neither a bound on its order nor a rank formula is required.
Appendix~\ref{sec:local} explains why the formal statement in
\cite{MITBSD}, which uses different local coefficients, gives exactly
the required finiteness.

\section{A universal obstruction polynomial}\label{sec:higher}

Dividing by the last coordinate identifies nontrivial solutions up to
scaling with pairs
\[
  u,v\in K^\times,\qquad u^m+v^m=1.
\]
We call \(u,v\) the normalized coordinates and write \(t=u^m\),
\(s=v^m=1-t\). With \(C_d\) as in \eqref{eq:height}, set
\[
  B=16C_d+20D,\qquad A=2^{d(1+2B)},\qquad
  N=N(d,D)=d(2A+1)^{d+1}.
\]

\begin{proposition}\label{prop:higher}
There is a nonzero polynomial \(P_{d,D}\in\Z[T]\), computable from
\(d,D\) alone, with the following property for every number field \(K\)
of degree \(d\) and absolute discriminant \(D\). The polynomial has a
root in \(K\) if and only if there is a nontrivial solution over \(K\)
for some integer \(m\ge4\).

If at least one normalized coordinate is not a root of unity, then
any such solution has \(m<N\). For \(m\ge N\), a nontrivial solution
exists precisely when
\begin{equation}\label{eq:higher-torsion}
  6\mid \frac{w}{\gcd(w,m)},\qquad w=|\mu(K)|,
\end{equation}
where \(\mu(K)\) is the group of roots of unity in \(K\).
Nontrivial solutions exist for infinitely many prime exponents if and
only if \(K\) contains a primitive cube root of unity.
\end{proposition}

We bound the heights of the \emph{powered} coordinates for two
reasons. A uniform bound for \(h(u^m)\) restricts \(t\) to an explicit
finite set. It also puts every preceding power \(1,u,\ldots,u^{m-1}\)
in the same set. Thus, if \(u\) has infinite order, counting its
distinct powers bounds \(m\). The same argument applies to \(v\).
It remains to treat pairs of roots of unity and to decide which
candidates for \(t\) lift to pairs \((u,v)\) over \(K\).

\subsection{A uniform height bound}
The relation \(t+s=1\) allows us to apply \eqref{eq:height} to both
powered coordinates. The key is that the radical counts each prime
only once, whereas every zero or pole of \(t\) or \(s\) has
multiplicity at least \(m\).

\begin{lemma}\label{lem:higher-height}
Let \(K\) have degree \(d\) and absolute discriminant \(D\).
For every normalized solution over \(K\) with \(m\ge4\),
\[
  H:=\max\{h(t),h(s)\}
    \le 16\left(C_d+\frac{5\log D}{4d}\right)\le B.
\]
\end{lemma}

\begin{proof}
For \(a\in K^\times\) the finite pole contribution to \(h(a)\) is
\[
  \lambda(a)=\frac1d\sum_{\mathfrak p}
    \max\{0,-\ord_{\mathfrak p}(a)\}\log \mathrm{N}\mathfrak p.
\]
Thus \(\lambda(a)\le h(a)\), and the corresponding zero contribution
satisfies \(\lambda(a^{-1})\le h(a^{-1})=h(a)\) by the product formula.

At a prime counted by \(r_K(t)\), the orders of \(t,s\) cannot both
vanish. If they differ, their minimum is the order of \(t+s=1\),
hence zero. If they agree, their common value must be negative, since
two elements of positive order cannot sum to \(1\).

Thus each prime contributes a zero of \(t\), a zero of \(s\), or a
common pole. Every nonzero order has absolute value at least \(m\),
as both elements are \(m\)-th powers in \(K\). Counting a common pole
only on the \(t\)-side gives
\[
  m r_K(t)
    \le \lambda(t^{-1})+\lambda(s^{-1})+\lambda(t)
    \le 2h(t)+h(s)\le 3H.
\]
Both \(t,s\) lie outside \(\{0,1\}\), and \(r_K(t)=r_K(s)\).
Applying \eqref{eq:height} to each and substituting the bound for
the radical gives
\[
  \left(1-\frac{15}{4m}\right)H
    \le C_d+\frac{5\log D}{4d}.
\]
The coefficient on the left is at least \(1/16\), with equality at
\(m=4\). This proves the first inequality. It is the statement
\texttt{FermatBound} in our normalization, since the unnormalized
height \(\mathtt{logHeight}_1(a)\) is \(d\,h(a)\).
The second inequality follows from \(16\cdot(5/4)=20\) and
\((\log D)/d\le D\) for \(d,D\ge1\).
\end{proof}

\subsection{Counting powers and treating torsion}
Let \(\mathcal F\) consist of all nonconstant polynomials in \(\Z[W]\)
of degree at most \(d\) with coefficients of absolute value at most
\(A\). Their roots form a set \(\mathcal T\subset\overline{\Q}\) of
cardinality at most \(N\): there are at most \((2A+1)^{d+1}\)
coefficient vectors and at most \(d\) roots per polynomial.

\smallskip
\noindent\emph{Coefficient bound.}
If \(a\in\overline{\Q}^{\times}\) has degree \(e\le d\) and
\(h(a)\le B\), then its primitive integral minimal polynomial \(f\)
with positive leading coefficient \(b\) belongs to \(\mathcal F\).

\begin{proof}
Let \(a_1,\ldots,a_e\) be the images of \(a\) under the embeddings
of \(F=\Q(a)\) into \(\mathbb C\). We first show that
\begin{equation}\label{eq:higher-mahler}
  b\prod_{i=1}^e\max\{1,|a_i|\}=\exp(eh(a)).
\end{equation}
We may compute \(h(a)\) over \(F\). Indeed, in an extension \(L/F\)
each complex embedding has \([L:F]\) extensions. The finite sum scales
by the same factor, since
\(\sum_{\mathfrak P\mid\mathfrak q}e_{\mathfrak P/\mathfrak q}
f_{\mathfrak P/\mathfrak q}=[L:F]\), with the ramification index
scaling the order and the residue degree scaling the log norm.

To identify the finite contribution to \(eh(a)\) with \(\log b\),
fix a rational prime \(\ell\) and
normalize \(|\ell|_\ell=\ell^{-1}\). The maximum of the
\(\ell\)-adic absolute values of the coefficients of \(f\) is \(1\)
by primitivity. This norm is multiplicative: after scaling each factor
to have norm \(1\), the reductions are nonzero polynomials over the
residue field, so their product is nonzero. Factoring \(f\) over
\(\overline{\Q}_\ell\) therefore gives
\[
  1=|b|_\ell
    \prod_{\sigma:F\hookrightarrow\overline{\Q}_\ell}
    \max\{1,|\sigma(a)|_\ell\}.
\]
For each \(\mathfrak q\mid\ell\) there are
\(n_{\mathfrak q}=[F_{\mathfrak q}:\Q_\ell]\) embeddings inducing
\(\mathfrak q\), each with
\(
  |\sigma(a)|_\ell^{n_{\mathfrak q}}
  =(\mathrm{N}\mathfrak q)^{-\ord_{\mathfrak q}(a)}.
\)
Here \(n_{\mathfrak q}\) is the product of the ramification index
and the residue degree.
Taking logarithms and summing over \(\ell\) therefore gives \(\log b\)
as the finite part of \(eh(a)\), proving \eqref{eq:higher-mahler}.

Expressing the coefficient of \(W^{e-j}\) in terms of the elementary
symmetric functions of the \(a_i\), we see from \eqref{eq:higher-mahler}
that its absolute value is at most
\[
  \binom{e}{j}\exp(eh(a))\le 2^e\exp(eB)\le A,
\]
where the last inequality uses \(\exp(1)<4\).
\end{proof}

Fix an embedding \(K\hookrightarrow\overline{\Q}\). Let \(a\) be
either coordinate of a normalized solution with \(m\ge4\).
The local definition of height and Lemma~\ref{lem:higher-height} give
\[
  h(a^j)=j h(a)\le h(a^m)\le B\qquad(0\le j\le m).
\]
All these powers have degree at most \(d\), so the coefficient bound
puts them in \(\mathcal T\). If \(a\) is not a root of unity, then
\(1,a,\ldots,a^m\) are distinct, whence \(m+1\le N\). In particular,
if exactly one coordinate is a root of unity, counting the powers
of the other still gives \(m<N\).

The roots of unity in \(K\) also lie in \(\mathcal T\), since their
heights vanish. Hence \(w\le N\), and \(\mu(K)\) is cyclic as a
finite subgroup of \(\mathbb C^\times\). Thus \(w\) is computable as
the largest \(j\le N\) for which the \(j\)-th cyclotomic polynomial
has a root in \(K\).

Suppose both coordinates are roots of unity. In a complex embedding,
\(|t|=|1-t|=1\) gives
\[
  1=(1-t)(1-t^{-1}),\qquad t^2-t+1=0.
\]
Thus \(t\) is a primitive sixth root of unity and \(s=t^{-1}\).
Conversely, if a primitive sixth root belongs to \(\mu(K)^m\), take
an \(m\)-th root in \(\mu(K)\) and its inverse as the two coordinates.

Since \(\mu(K)^m\) is cyclic of order \(w/\gcd(w,m)\), this proves
\eqref{eq:higher-torsion} for solutions with both coordinates torsion
at \emph{every} exponent, and hence for all solutions when \(m\ge N\).

When the test holds, either primitive sixth root can serve as \(t\).
Each of \(t,t^{-1}\) has \(\gcd(w,m)\) lifts independently, giving
exactly \(2\gcd(w,m)^2\) ordered normalized torsion pairs.
Jaswal \cite[Proposition~1.2]{Jaswal} gives the same test and count.
In particular the torsion tests at \(m=3\) and \(m=4\) are respectively
\(18\mid w\) and \(24\mid w\).

Any such torsion solution puts the primitive cube root \(t^2\) in
\(K\). Conversely, given a primitive cube root \(\omega\in K\), put
\(\eta=-\omega\). Then \(\eta+\eta^{-1}=1\) and \(\eta\) has order
six. For every prime \(p\ge5\) we have \(p\equiv\pm1\pmod 6\), so
\(\eta^p+\eta^{-p}=1\). Together with \(m<N\) in the nontorsion
case, this proves the assertion about infinitely many primes.

\subsection{Simultaneous descent}
A root \(t\) of \(f\) in the given field supplies only a candidate
for \(u^m\). We need \(m\)-th roots of both \(t\) and \(1-t\) in
that field, for the \emph{same} root \(t\) of \(f\).
We encode the ordered pairs of lifts \((u,v)\) by the values of
\(u+cv\). Write \(q_c\) for the monic polynomial with one factor
\(T-u-cv\) for each such pair over \(\overline{\Q}\), as \(t\)
ranges over the roots of \(f\).

\begin{remark}
If the projection fails to separate the pairs, a rational value
need not come from a rational pair. For \(f=2W-1\), \(m=4\) and
\(c=1\), opposite fourth roots of \(1/2\) give the rational root \(0\)
of \(q_1\). Yet \(1/2\) has no rational fourth root, since
\(\ord_2(1/2)=-1\). The four choices give a repeated root, excluded
by the gcd test below.

In contrast \(c=2\) separates the pairs: writing \(v=\xi u\) with
\(\xi^4=1\), the values of \(2(u+2v)^4=(1+2\xi)^4\) are
\(81,1,-7+24i,-7-24i\). These are distinct and nonzero, each with
four distinct lifts.
\end{remark}

We now choose \(c\) so that the value of \(u+cv\) determines both
coordinates over the field containing that value.

\begin{lemma}\label{lem:higher-descent}
Let \(f\in\Q[W]\) be squarefree of positive degree, with
\(f(0)f(1)\ne0\), and let \(m\ge1\). One can compute a nonzero
\(Q_{f,m}\in\Z[T]\) such that, for every number field \(L\), it has a
root in \(L\) if and only if there exist \(u,v\in L^\times\) with
\[
  u^m+v^m=1,\qquad f(u^m)=0.
\]
\end{lemma}

\begin{proof}
To compute \(q_c\) without first finding the pairs, form the algebra
\[
  R=\Q[W,U,V]/\bigl(f(W),\,U^m-W,\,V^m-(1-W)\bigr).
\]
Writing \(e=\deg f\), we have a basis
\[
  W^iU^jV^k,\qquad 0\le i<e,\quad 0\le j,k<m,
\]
by successive monic division after scaling \(f\) to have leading
coefficient \(1\).

Put \(r=em^2\), and let \(M_U,M_V\) be the multiplication matrices
of \(U,V\) in this basis. For an integer \(c\) set
\[
  q_c(T)=\det(TI_r-M_U-cM_V).
\]
Choose the least \(c\) in \(0\le c\le\binom{r}{2}\) for which
\(\gcd(q_c,q_c')=1\) in \(\Q[T]\).

To see that such a \(c\) exists, extend scalars to \(\overline{\Q}\).
Each of the \(e\) distinct roots of \(f\) gives two nonzero radicands,
each having \(m\) distinct \(m\)-th roots. By the Chinese remainder
theorem the algebra splits as a product of \(r\) copies of
\(\overline{\Q}\). The corresponding pairs \((u_i,v_i)\) are
distinct, since \(W\) is determined by \(U^m\).
In these coordinates
\[
  q_c(T)=\prod_{i=1}^r(T-u_i-cv_i).
\]
Each pair of indices \(i<j\) excludes at most one \(c\) through the
equality \(u_i+cv_i=u_j+cv_j\). Thus the search succeeds.

For the chosen \(c\), put \(\theta=U+cV\). The elements
\(1,\theta,\ldots,\theta^{r-1}\) form a basis after scalar extension
by the Vandermonde determinant, since the values \(u_i+cv_i\) are
distinct. They therefore form a basis already over \(\Q\).
Since \(q_c(\theta)=0\), we obtain an isomorphism
\[
  \Q[T]/(q_c)\ \xrightarrow{\ \sim\ }\ R,\qquad T\longmapsto\theta.
\]

Clear denominators and divide out the content of \(q_c\) to obtain
\(Q_{f,m}\) with positive leading coefficient. Evaluation at a root
in \(L\) gives a unital \(\Q\)-algebra map \(\Q[T]/(q_c)\to L\),
hence a map \(R\to L\) by the inverse isomorphism. The image of \(W\)
is neither \(0\) nor \(1\), so the images \(u,v\) of \(U,V\) are
nonzero and satisfy both equations.

Conversely, given such \(u,v\), evaluation at
\((W,U,V)=(u^m,u,v)\) defines a map \(R\to L\), so \(u+cv\) is a
root of \(Q_{f,m}\) in \(L\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:higher}]
Let \(\mathcal F^\circ\) consist of the squarefree members \(f\) of
\(\mathcal F\) with \(f(0)f(1)\ne0\). Define
\[
  Q_m(T)=\prod_{f\in\mathcal F^\circ}Q_{f,m}(T),\qquad
  P_{d,D}(T)=(T^2+T+1)\prod_{m=4}^{N-1}Q_m(T).
\]
All factors are nonzero. The bounds are integers computed from \(d,D\),
and the construction uses only coefficient enumeration, rational
arithmetic, determinants and polynomial gcds.

For \(4\le m<N\), a normalized solution gives \(h(u^m)\le B\)
by Lemma~\ref{lem:higher-height}. The primitive minimal polynomial
of \(u^m\) belongs to \(\mathcal F\) by the coefficient bound. It
belongs to \(\mathcal F^\circ\) by separability and \(u^m\notin\{0,1\}\).
Thus \(Q_m\) has a root in \(K\) by Lemma~\ref{lem:higher-descent}.
Conversely, a root of \(Q_m\) is a root of one of its factors, so the
same lemma gives a normalized solution at that very exponent.

For \(m\ge N\) every solution forces a primitive cube root in \(K\),
hence a root of \(T^2+T+1\). Conversely, a root of this factor gives a
solution at \(m=5\). Since \(5<N\), such a field already has a root
of \(Q_5\); the cyclotomic factor simply highlights the unbounded case.

For a prescribed \(m\ge4\) one uses \(Q_m\) alone below the cutoff
and \eqref{eq:higher-torsion} at or above it. For instance, even when
\(6\mid w\), no multiple of \(w\) at least \(N\) admits a solution.
\end{proof}

\subsection{A shorter exponent range}\label{sec:short-range}
Proposition~\ref{prop:higher} already gives the full higher-power
test. Readers interested only in the equivalence may go directly to
Section~\ref{sec:cubic}. Here we shorten the exponent range to a
bound linear in \(B\) for fixed \(d\). For a nonzero algebraic
integer of infinite order, we choose a prime \(p\) so that its
conjugates and their \(p\)-th powers are all distinct. The two
minimal polynomials nevertheless agree modulo \(p\). The resulting
divisibility of their resultant gives a lower bound for the height.

\begin{lemma}\label{lem:positive-height}
If \(\alpha\ne0\) has degree \(e\le d\) over \(\Q\) and is not a
root of unity, then \(h(\alpha)>1/(32d^2)\).
\end{lemma}
\begin{proof}
For a nonintegral number the leading coefficient in
\eqref{eq:higher-mahler} is at least two, so \(eh(\alpha)\ge\log2\).
Suppose then that \(\alpha\) is integral.

\emph{Preserving the degree.} By Bertrand's postulate choose a prime
\(4d<p<8d\). Put \(F=\Q(\alpha)\),
\(L=\Q(\alpha^p)\), and \(t=[F:L]\). Since \(t\le d<p\), choose
integers \(i,j\) with \(ip+jt=1\). For
\(b=\operatorname{N}_{F/L}(\alpha)\) we have \(b^p=(\alpha^p)^t\).
Thus \(w=(\alpha^p)^i b^j\in L\) satisfies \(w^p=\alpha^p\).
Since a primitive \(p\)-th root of unity has degree \(p-1>d\),
\(\alpha/w=1\). This proves \(F=L\).

\emph{A lower bound for the resultant.}
Write \(\alpha_1,\ldots,\alpha_e\) for the conjugates, and put
\[
 f(X)=\prod_i(X-\alpha_i),\qquad
 f_p(X)=\prod_i(X-\alpha_i^p).
\]
Both are monic integral and separable, the second by \(F=L\).
They have no common root: otherwise an automorphism of the normal
closure would carry a conjugate to its \(p\)-th power. Iterating to
the order of the automorphism would make that conjugate a root of
unity. Reduction of the elementary symmetric functions modulo \(p\)
in the ring of integers of the normal closure gives \(f_p\equiv f\)
modulo \(p\), by Frobenius and the integrality of the coefficients.
Hence \(f_p=f+pg\) for \(g\in\Z[X]\), and
\[
  |\operatorname{Res}(f,f_p)|=p^e|\operatorname{Res}(f,g)|\ge p^e.
\]

\emph{Comparison with height.}
The absolute Vandermonde determinant on all \(2e\) roots is this
resultant in absolute value times
\(\sqrt{|\disc(f)\disc(f_p)|}\), hence at least \(p^e\).
Each row belonging to a root \(z\) has Euclidean norm at most
\(\sqrt{2e}\max(1,|z|)^{2e-1}\). Hadamard's inequality and
\eqref{eq:higher-mahler} therefore give
\[
 p^e\le (2e)^e
        \exp\big((2e-1)(p+1)e h(\alpha)\big).
\]
Now \(\log(p/(2e))>\log2>1/2\) and
\((2e-1)(p+1)<16d^2\). This proves the assertion.
\end{proof}

\begin{corollary}\label{cor:short-range}
Put \(M=32d^2B\). Every solution with \(m\ge4\) and at least one
nontorsion normalized coordinate has \(m<M\). For the \emph{combined}
criterion of Theorem~\ref{thm:main}, retaining the cubic test, one
may replace \(P_{d,D}\) by
\[
  P^{\rm red}_{d,D}(T)=(T^2+T+1)Q_4(T)
               \prod_{\substack{5\le p<M\\p\ {\rm prime}}}Q_p(T).
\]
\end{corollary}
\begin{proof}
For that coordinate \(\alpha\), Lemmas~\ref{lem:higher-height}
and~\ref{lem:positive-height} give \(m/(32d^2)<h(\alpha^m)\le B\).
If the cubic test passes, no failing exponent is divisible by three:
raising all three coordinates to \(m/3\) would contradict the test.
Every remaining integer \(m\ge4\) is divisible by four or by a prime
\(p\ge5\); raising the coordinates to the quotient reduces to that
divisor. At the reduced exponent, either the cyclotomic factor suffices
or the height bound and Lemma~\ref{lem:higher-descent} supply the
corresponding factor. Every root conversely gives a solution.
The reduced product works \emph{in conjunction with} the cubic test.
To detect higher powers separately one can use
\(P^{\rm red}_{d,D}Q_6Q_9\): an integer \(m\ge4\) not divisible by
four or a prime at least five has the form \(3^a\) or \(2\cdot3^a\),
so it is divisible by nine or six.
\end{proof}

\section{The cubic and the affine class group}\label{sec:cubic}

Let \(K\) be a number field.  Write
\[
 E:\ Y^2=X^3-432,\qquad C:\ B^2=A^3+16
\]
for the elliptic curves given by these affine equations, with origin
\(O\) at infinity on each smooth projective model.  Put
\[
 P=(12,36)\in E(\Q),\qquad S_K=K[A,B]/(B^2-A^3-16).
\]
As the coordinate ring of the smooth affine curve \(C\setminus\{O\}\)
over \(K\), \(S_K\) is Dedekind.  Its class group \(\Cl(S_K)\) is the
group of nonzero fractional ideals modulo principal fractional ideals,
not the class group of the ring of integers of \(K\).

\begin{proposition}\label{prop:cubic}
Let \(K\) be a number field containing no primitive cube root of unity.
Then \(x^3+y^3=z^3\) has no solution in \(K\) with \(xyz\ne 0\) if and
only if
\[
 \#\Cl(S_K)\in\{3,9\}.
\]
\end{proposition}

The proposition tests whether \(E(K)\) consists of \(O,P,-P\) by
counting points on \(C\), since \(\Cl(S_K)\simeq C(K)\).  For the
forward implication we use \(\psi:C\to E\) with three \(K\)-points
in its kernel; for the converse, \(\phi:E\to C\), injective on
\(K\)-points.  This leaves \(\#E(K)=9\) to exclude.  A point of order
nine can occur, but it forces a point not killed by \(9\).

\subsection*{The two groups}
For now let \(K\) be any number field.
The projective linear transformation
\[
 [x:y:z]\longmapsto[12z:36(x-y):x+y]
\]
identifies the Fermat cubic with \(E\).  Its inverse is
\([X:Y:Z]\mapsto[36Z+Y:36Z-Y:6X]\), and the pullback of
\(Y^2Z-X^3+432Z^3\) is \(1728(x^3+y^3-z^3)\).  The trivial
\(K\)-points, those with \(xyz=0\), are the distinct points
\[
 [1:-\xi:0],\qquad [1:0:\xi],\qquad [0:1:\xi]
 \qquad (\xi\in K,\ \xi^3=1).
\]
For \(\xi=1\) their images are \(O,P,-P\), respectively.

Prime ideal factorization identifies fractional ideals of \(S_K\)
with divisors \(D\) on \(C\setminus\{O\}\) over \(K\).  Write
\(\overline D\) for extension by zero at \(O\) and compute degrees
by weighting closed points by their residue degrees over \(K\).  Then
\[
 D\longmapsto \overline D-(\deg D)(O)
\]
identifies \(\Cl(S_K)\) with degree-zero divisors on \(C\) over \(K\)
modulo principal divisors.  Indeed, restriction is inverse, and the
affine divisor of \(f\in K(C)^\times\) maps to its projective divisor
since the latter has degree zero.

For any such degree-zero divisor \(D_0\), Riemann--Roch gives
\(\dim_K L(D_0+(O))=1\), since the complementary divisor has degree
\(-1\).  Hence \(D_0+(O)\) is equivalent to a unique effective divisor
of degree one, necessarily \((T)\) for some \(T\in C(K)\).
The resulting bijection \(T\mapsto [(T)-(O)]\) respects the group law
by the chord and tangent rule: each line cuts out a divisor equivalent
to \(3(O)\), the intersection with the line at infinity.  Thus
\begin{equation}\label{eq:cubic-class}
 \Cl(S_K)\simeq C(K)
\end{equation}
as groups; see also \cite[\S2.2 and \S2.4]{Clark}.

The curves \(C\) and \(E\) are \(K\)-isomorphic precisely when \(-3\)
is a square in \(K\), equivalently when \(K\) contains a primitive cube
root of unity.  After translation on \(E\) an isomorphism would preserve
origins, hence have the form
\((X,Y)=(t^2 A,t^3 B)\) for some \(t\in K^\times\)
\cite[Chap.~III, \S1]{Silverman}.  This requires \(t^6=-27\), so
\((t^3/3)^2=-3\); conversely one can take \(t=\sqrt{-3}\).
In this case \(\#C(K)=\#E(K)\ge9\), with equality exactly when all
solutions are trivial (Corollary~\ref{cor:allcubic}).

\subsection*{The comparison maps}
For \(b\in K^\times\), write \(E_b\) for the elliptic curve
\(v^2=u^3+b\).  Both maps arise from the isogeny
\(E_b\to E_{-27b}\) of \cite[\S1]{BES}, given for \(u\ne 0\) by
\[
 (u,v)\longmapsto
 \left(\frac{u^3+4b}{u^2},\,\frac{v(u^3-8b)}{u^3}\right).
\]
The target equation follows from
\[
 (u^3+b)(u^3-8b)^2=(u^3+4b)^3-27bu^6.
\]
The rational map extends to a morphism of smooth projective curves.
The points above \(O\) are the poles of the first coordinate:
\(O\) and the two geometric points \((0,\pm\sqrt b)\).  The morphism
preserves the origin, hence is a homomorphism.  In characteristic zero
it is separable, so its degree is the size of this geometric kernel,
namely three
\cite[Chap.~III, \S4]{Silverman}.

Taking \(b=16\) gives \(\psi:C\to E\), with
\[
 \ker\bigl(\psi:C(K)\to E(K)\bigr)=\{O,(0,4),(0,-4)\}.
\]
For \(b=-432\) we have \(-27(-432)=27^2\cdot16\), so rescaling the
output by \((u,v)\mapsto(u/9,v/27)\) gives \(\phi:E\to C\), with
\(\phi(P)=(0,4)\).  Its nonidentity geometric kernel points are
\((0,\pm12\sqrt{-3})\).  Thus \(\phi\) is injective on \(K\)-points
when \(-3\) is not a square in \(K\).

\subsection*{The order-nine obstruction}
On \(E_b\) a point with \(v=0\) has order two.  For \(v\ne0\) a
finite point has order three exactly when its double has the same
abscissa, since it cannot equal its double.  The tangent formula gives
\begin{equation}\label{eq:cubic-three}
 \left(\frac{3u^2}{2v}\right)^2-2u=u
 \quad\Longleftrightarrow\quad u(u^3+4b)=0.
\end{equation}
In particular \(P\) has order three.  If \(-3\) is not a square in
\(K\), then \(E(K)[3]=\langle P\rangle\): \(X=0\) would give
\(Y^2=12^2(-3)\), and the only cube root of \(1728\) in \(K\) is \(12\).
Thus if \(\#E(K)=9\) in this case, \(E(K)\) is cyclic and \(P\) is a triple.

\begin{lemma}\label{lem:cubic-nine}
If \(3Q=P\) for some \(Q\in E(K)\), then \(3\) is a cube in \(K\)
and \(E(K)\) contains a point not killed by \(9\).
\end{lemma}

\begin{proof}
The point \(Q\) has order nine.  Use coordinates
\(u=(X-12)/4\), \(v=(Y-6X+36)/8\), in which
\[
 v(v+6u+9)=u^3,\qquad P=(0,0),\qquad -P=(0,-9).
\]
For each line \(v=mu+n\), the product of the three ordinates at its
intersections with the curve, counted with multiplicity, is \(n^3\).
Indeed, the abscissas are the roots of
\[
 F(U)=U^3-(mU+n)(mU+n+6U+9).
\]
For \(m\ne0\) the product is \(-m^3F(-n/m)=n^3\), and for \(m=0\)
the assertion is immediate.

Write \((u_R,v_R)\) for the coordinates of a finite point \(R\).
Neither line used to compute \(3Q=Q+2Q\) is vertical, since
\(2Q,3Q\ne O\).  The tangent at \(Q\) meets the curve again at
\(-2Q\), so its intercept \(n\in K\) satisfies
\[
 v_Q^2 v_{-2Q}=n^3.
\]
Here \(n\ne0\), since only \(P\) has \(v=0\).

The chord through \(Q,2Q\) meets the curve again at
\(-3Q=-P=(0,-9)\).  Its intercept is therefore \(-9\), giving
\[
 v_Q v_{2Q}(-9)=(-9)^3,\qquad v_Q v_{2Q}=(-9)^2=81.
\]
At \(u=u_{2Q}\) the quadratic in \(v\) has roots \(v_{2Q},v_{-2Q}\),
so \(v_{2Q}v_{-2Q}=-u_{2Q}^3\).  Multiplying the tangent and chord
identities therefore gives \(-(v_Q u_{2Q})^3=81n^3\).  Hence
\[
 \delta=-\frac{v_Q u_{2Q}}{3n}\in K,\qquad \delta^3=\frac{81}{27}=3.
\]

By \eqref{eq:cubic-three}, \(E_{-48}(\Q)[3]=\{O\}\):
\(-48\) is not a square and \(192=4^3\cdot3\) is not a cube in
\(\Q\).  Thus multiplication by \(3\) is injective on \(E_{-48}(\Q)\),
so \((4,4)\in E_{-48}(\Q)\) is not killed by \(9\).
The origin-preserving \(K\)-isomorphism \(E_{-48}\to E\) given by
\((x,y)\mapsto(X,Y)=(\delta^2x,3y)\) carries this point to
\(T=(4\delta^2,12)\), so \(9T\ne O\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cubic}]
Since \(K\) contains no primitive cube root of unity, the trivial
points correspond precisely to \(\langle P\rangle\).  If all solutions
are trivial, then \(\#E(K)=3\), so \(\psi(C(K))\) has order one or
three.  The kernel of \(\psi\) on \(C(K)\) has order three, whence
\(\#C(K)\in\{3,9\}\).  Now apply \eqref{eq:cubic-class}.

Conversely, suppose \(\#\Cl(S_K)\in\{3,9\}\).  By
\eqref{eq:cubic-class} and injectivity of \(\phi\) on \(K\)-points,
the order of \(E(K)\) divides nine and is divisible by three.
If it were nine, a point \(Q\) outside \(E(K)[3]=\langle P\rangle\)
would have order nine, with \(3Q=\pm P\).  Choose the sign of \(Q\)
so that \(3Q=P\).  Lemma~\ref{lem:cubic-nine} then gives a point
not killed by nine, contrary to Lagrange's theorem.  Hence
\(E(K)=\langle P\rangle\), which proves the converse.
\end{proof}

\begin{remark}
A cyclic \emph{subgroup} of order nine can occur even over a number
field \(K\subset\mathbb R\).
Indeed, \eqref{eq:cubic-three} gives nine geometric points in \(E[3]\).
The nonconstant map \([3]\) is surjective over \(\overline{\Q}\),
so its fibre over \(P\) also has nine points, each of order nine.
Complex conjugation fixes at least one, whose coordinates generate
such a field.
\end{remark}

\begin{remark}
When \(-3\) is not a square in \(K\), there is also a factoriality
criterion on \(E\) itself.  Put
\[
 R_K=\bigl(K[X,Y]/(Y^2-X^3+432)\bigr)[(X-12)^{-1}].
\]
Inverting \(X-12\) removes \(P\) and \(-P\) from \(E\setminus\{O\}\).
Restriction on divisor classes is surjective with kernel generated
by the classes of the removed points, since the function field is
unchanged.  The argument of \eqref{eq:cubic-class} on \(E\) thus gives
\(\Cl(R_K)\simeq E(K)/\langle P\rangle\).  As \(R_K\) is Dedekind,
it is factorial exactly when the cubic has no nontrivial solution.
\end{remark}

\begin{remark}
The line calculation in Lemma~\ref{lem:cubic-nine} is a direct
version of classical three-descent. The descent homomorphism in
\cite{Kozuma} sends \(P\) to the class of \(9^2\), which is the class
of \(3\) modulo cubes. If \(3Q=\pm P\), this class must vanish.
The point \(T\) in the proof is the image of the example \((4,4)\)
on \(y^2=x^3-48\) in \cite{ST}, under
\((x,y)\mapsto(\delta^2 x,3y)\).
\end{remark}

\begin{corollary}\label{cor:allcubic}
The equivalence of Proposition~\ref{prop:cubic} holds over every
number field, including those containing a primitive cube root of unity.
\end{corollary}
\begin{proof}
It remains to consider \(K\) containing \(\sqrt{-3}\). Its sixth
power is \(-27\), so \(C\) and \(E\) are isomorphic over \(K\).
Each coordinate line contains three distinct \(K\)-points of the
Fermat cubic. The three sets are disjoint. Hence \(E(K)\) has at
least nine points and has exactly nine if and only if every point is
trivial. Now use \(\Cl(S_K)\simeq C(K)\). This settles the cubic,
although such a field always fails at exponent five.
\end{proof}

\section{Deciding the class-number condition}\label{sec:descent}

The prime-power stopping argument of \cite[\S 3]{Precursor} was given
for the Fermat cubic.  We apply it at the prime \(2\) to the auxiliary
curve \(C\).  We alternate a search for a point of infinite order with
a search for a Selmer bound that forces rank zero.

\begin{proposition}\label{prop:decision}
Let \(K\) be a number field given by a defining polynomial.  Let \(C\)
be the smooth projective model of \(B^2=A^3+16\), with origin \(O\) at
infinity, and put \(S_K=K[A,B]/(B^2-A^3-16)\).
If \(\Sha(C/K)[2^\infty]\) is finite, one can decide whether
\[
  \#\Cl(S_K)=\#C(K)\in\{3,9\}.
\]
The algorithm requires no bound on the order of \(\Sha(C/K)[2^\infty]\).
\end{proposition}

\begin{proof}
The divisor-class identification \eqref{eq:cubic-class} holds over
every \(K\).
By Mordell--Weil, write \(C(K)\simeq\Z^r\oplus T\) with
\(T=C(K)_{\mathrm{tors}}\).  We must decide whether
\(\#T\in\{3,9\}\) and \(r=0\).

Choose places \(v\mid 5\) and \(w\mid 7\), both of good reduction.
Writing \(\widetilde C_v/k_v\) and \(\widetilde C_w/k_w\) for the
reductions over the respective residue fields, compute
\[
  m=\#\widetilde C_v(k_v)\cdot\#\widetilde C_w(k_w).
\]
For each prime \(\ell\), at least one of these places has residue
characteristic different from \(\ell\), so reduction there is
injective on \(T[\ell^\infty]\) by
\cite[Proposition~VII.3.1(b)]{Silverman}.  Hence \(\#T\mid m\)
and \(T=C[m](K)\).  Factoring the coordinate algebra of the finite
\'etale fibre \([m]^{-1}(O)\) gives all these points.
Answer no if \(\#T\notin\{3,9\}\).

To test the rank, recall that for \(n\geq 2\) the global Kummer
sequence maps \(H^1(K,C[n])\) onto \(H^1(K,C)[n]\).
A class in \(H^1(K,C[n])\) belongs to \(\Sel_n(C/K)\) if and only
if its restriction at every place \(v\) lies in the local Kummer
image of \(C(K_v)/nC(K_v)\).  By local exactness this means precisely
that its image in \(H^1(K,C)[n]\) vanishes at every completion,
that is, belongs to \(\Sha(C/K)[n]\).  Thus
\[
  0\longrightarrow C(K)/nC(K)\longrightarrow\Sel_n(C/K)
   \longrightarrow\Sha(C/K)[n]\longrightarrow 0.
\]
In particular, for \(j\geq 1\),
\[
  s_j:=\#\Sel_{2^j}(C/K)
   =2^{jr}\,\#T[2^j]\,\#\Sha(C/K)[2^j].
\]
After the torsion test, \(\#T[2^j]=1\).  A positive rank would
contribute a factor of at least \(2^j\).  Thus \(s_j<2^j\)
certifies rank zero; equality would still allow rank one.

For \(j=1,2,\ldots\), perform the following two finite computations
in turn, stopping as soon as either gives an answer.
\begin{enumerate}
\item In a fixed \(\Q\)-basis of \(K\), inspect all pairs \((A,B)\)
whose coefficients are fractions \(a/b\) with \(a,b\in\Z\),
\(|a|\leq j\) and \(1\leq b\leq j\).  Answer no if a pair gives a
point of \(C(K)\) outside \(T\).
\item Compute \(s_j\) by Lemma~\ref{lem:fixed-level-selmer} below.
Answer yes if \(s_j<2^j\).
\end{enumerate}
The boxes exhaust \(K^2\).  If \(r>0\), some finite box therefore
contains the coordinates of a nontorsion point.  The second test can never
give a positive answer in this case.  If \(r=0\), no box can give
a negative answer, and finiteness of \(\Sha(C/K)[2^\infty]\) gives
\[
  s_j\leq\#\Sha(C/K)[2^\infty]<2^j
\]
for all sufficiently large \(j\).  This proves termination without
having to recognize stabilization or to know the bound in advance.
By Corollary~\ref{cor:allcubic} a positive answer is equivalent to
the absence of a nontrivial cubic solution, including when \(K\)
contains a primitive cube root of unity.
\end{proof}

The external comparison theorem of \cite{ShaAV} enters through
Proposition~\ref{prop:sha}, which supplies the finiteness hypothesis
for every \(K\).  For the local comparison see Appendix~\ref{sec:local}.
Finiteness is needed only for termination in rank zero.  Neither
stopping certificate nor the computation at a single level depends on it.

\subsection*{Computing one Selmer group}
The remaining task is finite descent at a prescribed level. The proof
below gives the details needed for effectiveness. The decision procedure
resumes in Section~\ref{sec:decision-proof}.

\begin{lemma}\label{lem:fixed-level-selmer}
Given \(K\) and an integer \(n\geq 2\), one can compute the full group
\(\Sel_n(C/K)\).
\end{lemma}

\begin{proof}
For general \(n\)-descent see \cite[Theorem~2.2]{CFO}.  We give a
direct algorithm using a common splitting field.  Outside a finite
set of places the local Kummer condition amounts to unramifiedness.
Over the splitting field, Kummer theory will represent the restrictions
of these unramified classes by pairs of units modulo \(n\)-th powers.
Adjoining roots of the unit generators therefore gives a single finite
extension over which every candidate becomes trivial. We can then list
the global classes by finite group cohomology and test them at the
remaining places.

\emph{The splitting field and exceptional primes.}
Put \(V=C[n](\overline K)\) and \(L=K(V,\mu_n)\), computable by
division polynomials and factorization over number fields.  Let
\(\Sigma\) consist of the finite places of \(K\) above \(6n\) and
those below primes of \(L\) of norm at most
\(2^{[L:\Q]}|\disc L|\).  Write \(\Sigma_L\) for all primes above
\(\Sigma\).  By the Minkowski bound every ordinary ideal class of
\(\mathcal O_L\) has an integral representative of norm at most this
bound.  Hence \(\mathcal O_{L,\Sigma_L}\) is a principal ideal domain,
which will allow us to represent the relevant Kummer classes by units.
The primes can be listed from an integral basis, itself obtainable
by testing integrality on the finitely many cosets of an order in its
trace dual.  No computation of \(\Cl(S_K)\) is involved.

\emph{The local condition away from \(\Sigma\) and infinity.}
At a finite place \(v\notin\Sigma\), the given model has good reduction
since its discriminant is \(-2^{12}3^3\).  Here the Kummer image in
\(H^1(K_v,V)\) is the unramified subgroup.  Indeed, multiplication
by \(n\) on the good model is finite \'etale, so all division fibres
of integral sections are unramified, and properness extends every
local point to such a section.  This gives the inclusion.

For equality it suffices to compare orders.  Smoothness and Hensel's lemma give
surjective reduction, with uniquely \(n\)-divisible kernel since
\([n]\) is \'etale at the origin.  Hence \(C(K_v)/nC(K_v)\) has order
\(\#\widetilde C_v(k_v)[n]\), with \(k_v\) the residue field.
Reduction identifies this last torsion group with \(V^{F_v=1}\)
for Frobenius \(F_v\).  Evaluation at \(F_v\) identifies unramified
cohomology with \(V/(F_v-1)V\): every value defines a continuous
cocycle on the procyclic residue Galois group, factoring through the
quotient of order \(n\) times the order of \(F_v\) on \(V\).
The kernel and cokernel of \(F_v-1\) have the same order, proving
the assertion.

\emph{Generators for the units.}
We next compute generators of \(U=\mathcal O_{L,\Sigma_L}^{\times}\)
unconditionally; compare \cite[\S5]{Lenstra}.
Let \(S\) be \(\Sigma_L\) together with all infinite places of \(L\).
Use the logarithmic map \(\lambda(u)=(\log |u|_w)_{w\in S}\), with
squared modulus at complex places and
\(|u|_{\mathfrak q}=(N\mathfrak q)^{-\ord_{\mathfrak q}(u)}\).
By the \(S\)-unit theorem the image spans the hyperplane of coordinate
sum zero.  Enumerate elements of \(L^\times\), testing membership in
\(U\) by ideal factorization.  Search for \(\#S-1\) elements \(u_i\)
with independent logarithmic vectors, increasing both the search box
and the precision of interval tests for a nonzero minor.  A nonzero
minor will eventually be certified; no test for exact dependence is
needed.

Choose an integer \(H>\sum_i\|\lambda(u_i)\|_\infty\).
Multiplying any \(u\in U\) by suitable powers of the \(u_i\) gives
\(u'\) with \(\|\lambda(u')\|_\infty\le H\), by reducing the real
coefficients in this basis modulo \(\Z\).  Then
\(\ord_{\mathfrak q}(u')\ge-2H\) at every finite prime, and
every conjugate of \(u'\) has modulus at most \(3^H\).
Thus for \(d_0=\prod_{\mathfrak q\in\Sigma_L}(N\mathfrak q)^{2H}\),
\(d_0u'\) is integral with conjugates bounded by \(d_0 3^H\).
In an integral basis with trace-dual basis \((b_i^*)\), the absolute
value of its \(i\)-th coordinate is therefore bounded by
\(d_0 3^H\sum_{\sigma:L\hookrightarrow\mathbb C}|\sigma(b_i^*)|\).
Rational upper bounds give a finite search box.
Keep every element of this box which, on division by \(d_0\), belongs
to \(U\).  The resulting quotients and the \(u_i\) generate \(U\),
including its torsion.

\emph{A finite list of global classes.}
Let \(M\) be the normal closure over \(K\) of the extension of \(L\)
obtained by adjoining \(n\)-th roots of the generators of \(U\).
At finite places outside \(\Sigma\), both \(V\) and \(\mu_n\) are
unramified, and adjoining \(n\)-th roots of units is unramified.
Thus \(M/K\) and all classes inflated from \(\operatorname{Gal}(M/K)\)
are unramified there.  We claim that inflation gives an isomorphism
\[
  H^1(\operatorname{Gal}(M/K),V)
  \ \simeq\ H^1_{\Sigma}(K,V),
\]
where the right side consists of the classes in \(H^1(K,V)\)
unramified at all finite places outside \(\Sigma\).

Indeed, over \(L\) we may identify \(V\) with \(\mu_n^2\).
By Kummer theory the restriction of such a class
is given by two elements of \(L^\times/L^{\times n}\).
Each representative has valuation divisible by \(n\) outside
\(\Sigma_L\), since its \(n\)-th root lies locally in an unramified
extension there.  Its ideal in \(\mathcal O_{L,\Sigma_L}\) is thus
an \(n\)-th power of a principal ideal.  Dividing by an \(n\)-th
power gives a unit in \(U\), whose \(n\)-th roots lie in \(M\).
Thus the class restricts to zero over \(M\).
The asserted isomorphism follows by inflation--restriction since
\(G_M=\operatorname{Gal}(\overline K/M)\) acts trivially on \(V\).

Factoring a primitive element's polynomial in \(M\) gives the
automorphisms of \(M/K\) and hence their action on torsion coordinates.
Enumerate all crossed homomorphisms on this finite group modulo coboundaries.
This finite list contains every Selmer class, and every class on it
already satisfies the local conditions at finite places outside \(\Sigma\).

\emph{From local conditions to local points.}
It remains to impose the local Kummer conditions at \(\Sigma\) and
at infinity.  For a candidate cocycle \(c\), descend \(C_M\) using
the action \(\sigma * P=\sigma P+c(\sigma)\).  The resulting curve
\(X_c\) has a \(K_v\)-point precisely when the image of \(c\) in
\(H^1(K_v,C)\) vanishes, which by local Kummer exactness is the
required condition.

\emph{Equations for \(X_c\).}
The action preserves the very ample divisor
\(D=[n]^*(O)\) of degree \(n^2\).  A function \(\psi_n\) with divisor
\(D-n^2(O)\) is the product of \(A-A(P)\) over the pairs
\(\{P,-P\}\) in \(V\) with \(P\ne -P\), times \(B\) if \(n\) is
even.  Indeed the factors give simple zeros at exactly the nonzero
points of \(V\) and have poles only at \(O\).  Thus the functions
\[
  A^a B^b/\psi_n,\qquad
  a\geq 0,\quad b\in\{0,1\},\quad 2a+3b\leq n^2,
\]
form a basis of its Riemann--Roch space: the numerators have distinct
pole orders \(0,2,\ldots,n^2\) at \(O\).  The action on functions is
\((\sigma * f)(P)=f^\sigma(P-c(\sigma))\), where \(\sigma\) acts on
the coefficients of \(f\).  Solve the invariance equations by linear
algebra over \(K\).  By semilinear descent the resulting \(K\)-basis
\(f_1,\ldots,f_{n^2}\) of invariants is a basis over \(M\) after
extension of scalars.  Compute the kernel of
\[
 K[Z_1,\ldots,Z_{n^2}]\longrightarrow M(C)[T],
 \qquad Z_i\longmapsto T f_i .
\]
One can eliminate over \(K\) using a defining polynomial for \(M/K\)
and the affine equation of \(C\), adjoining an inverse of a common
denominator before eliminating.  This computes the relations on a
dense open, hence the homogeneous ideal of the descended projective
embedding of \(X_c\).

\emph{Archimedean places.}
Complex places impose no condition.  At each real embedding, isolated
by the corresponding real root of the defining polynomial of \(K\),
use quantifier elimination over real closed fields on the affine
charts \(Z_i=1\).

\emph{Local equations at a finite place.}
Fix \(v\in\Sigma\), with corresponding prime \(\mathfrak p_v\) of
\(\mathcal O_K\) and maximal ideal \(\mathfrak m_v\) of \(\mathcal O_{K_v}\).
A projective point can be scaled to be integral with a unit coordinate,
so it suffices to test for integral points on these same charts.
To lift an approximate point we need a choice of equations with
independent differentials near the point.

On each chart take generators of its ideal \(I\) over \(K\).
For each choice of \(n^2-2\) of them, let
\(J\) be the ideal they generate and form the maximal minors
\(\Delta\) of the Jacobian of the selected equations.  Compute
generators \(h\) of the ideal quotient \((J:I)\) by elimination.
On \(h\ne0\) the selected equations suffice.  The opens
\(h\Delta\ne0\) cover the curve: at any local point smoothness gives
\(n^2-2\) independent differentials, a basis of the conormal space
of this curve in \(\mathbb A^{n^2-1}\).  By Nakayama's lemma those
equations generate the ideal locally, so some \(h\) is nonzero there.
Here ideal quotients by finitely generated ideals commute with field
extension by flatness.

\emph{The finite-place test.}
Clear denominators in the equations and in \(h\) at \(v\), taking
the minors after this scaling.
For \(m=1,2,\ldots\), test all charts modulo \(\mathfrak p_v^m\),
using representatives in \(\mathcal O_K\) since
\(\mathcal O_K/\mathfrak p_v^m\simeq\mathcal O_{K_v}/\mathfrak m_v^m\).
If no tuple satisfies all the equations, reject the candidate.
In the absence of a local point this occurs at some finite level by
compactness: the sets of integral tuples satisfying the congruences
on the finitely many charts are nested and closed.

Conversely, accept at this place if a passing tuple
\(a\) has \(h(a)\Delta(a)\ne0\) for some choice above and, writing
\(e=v(\Delta(a))\) with \(v\) normalized to have value group \(\Z\),
\[
 m>e+\max\{e,v(h(a))\}.
\]
Freeze the coordinate outside the minor.  By the adjugate formula a
Newton correction for the selected equations has valuation at least
\(m-e\) in each entry.  It preserves the valuations of \(h,\Delta\)
and raises the error valuation to at least \(2(m-e)>m\).  Iteration
converges to a zero with \(h\ne0\), hence a zero of all equations.
At an actual local point, sufficiently close representatives satisfy
this test since some \(h\Delta\) is nonzero there, even at bad reduction.
Thus the test terminates whether or not a local point exists.

Retaining exactly the candidates that pass every local test gives
\(\Sel_n(C/K)\), with addition inherited from the finite cocycle
calculation.
\end{proof}

\section{The decision procedure}\label{sec:decision-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{The equivalence.}
Corollary~\ref{cor:allcubic} treats \(m=3\), and
Proposition~\ref{prop:higher} treats every \(m\ge4\).
The bounds \(B,A,N\) of Section~\ref{sec:higher} are nondecreasing
in both \(d\) and \(D\). Enlarging either parameter retains all
required minimal polynomials and exponents. Conversely, any extra
root still gives a solution by Lemma~\ref{lem:higher-descent} or
the fifth-power example. This proves the assertion for upper bounds.

\emph{Decidability.}
Compute \(d,D\) by number-field arithmetic. The finiteness theorem
\cite[Theorem~1.1]{ShaAV}, or the formal statement together with
Proposition~\ref{prop:sha}, gives finiteness of
\(\Sha(C/K)[2^\infty]\). Proposition~\ref{prop:decision} therefore
decides the class-number condition. Factoring the individual factors
of \(P_{d,D}\) over \(K\) decides the second condition.

\emph{Recovering a solution.}
For the combined test we may use the shorter product of
Corollary~\ref{cor:short-range}. The order of the following steps
ensures that only three trivial cubic points need to be considered.
\begin{enumerate}
\item Test \(T^2+T+1\) for a root \(\omega\in K\).
If one exists, take \(\eta=-\omega\). Then
\(\eta^5+\eta^{-5}=1\).
\item Apply the class-number test. If it fails, we obtain a point
of \(E(K)\) outside \(\{O,P,-P\}\) as follows. A nontorsion point
of \(C(K)\) has nontorsion image under \(\psi\), since the kernel
is finite. If the torsion order test failed instead, the image of
\(C(K)_{\rm tors}\) has order \(\#C(K)_{\rm tors}/3\), which does
not divide three. Enumerating this finite image therefore suffices.
In either case, apply the inverse projective map of
Section~\ref{sec:cubic} to recover a nontrivial cubic solution.
\item Test the remaining determinant factors of \(P^{\rm red}_{d,D}\)
for linear factors over \(K\). Given a root, express \(U,V\) in
the basis of powers of the separating element by rational linear
algebra. Evaluation at the root gives a normalized solution at the
exponent indexing the factor.
\end{enumerate}
If no step produces a solution, \(\mathrm{FLT}(K)\) holds. At no
stage is it necessary to multiply out the product.
\end{proof}

\begin{corollary}[A finite arithmetic certificate]\label{cor:certificate}
Write \(T_C=C(K)_{\rm tors}\). Then \(\mathrm{FLT}(K)\) holds if
and only if \(P^{\rm red}_{d,D}\) has no linear factor over \(K\),
\(\#T_C\in\{3,9\}\), and there is an integer \(j\ge1\) such that
\[
                   \#\Sel_{2^j}(C/K)<2^j .
\]
\end{corollary}
\begin{proof}
A single strict Selmer inequality forces rank zero by the Kummer
sequence, so the torsion test gives the class-number condition.
Conversely, if the class-number condition holds, the rank is zero
and the torsion order is odd. Finiteness of \(\Sha(C/K)[2^\infty]\)
then bounds the Selmer orders independently of \(j\), as in
Section~\ref{sec:descent}. Apply Corollary~\ref{cor:short-range}.
Checking a proposed index requires only finite computations. It is
the existence of a suitable index in rank zero that uses finiteness.
\end{proof}

\subsection*{The example in the introduction}
The field \(K=\Q(\sqrt6)\) illustrates why the torsion test alone
does not suffice. A place over five has residue field \(\mathbb F_5\);
the place over seven has residue field \(\mathbb F_{49}\).
Direct counting gives six points on the reduction of \(C\) over
\(\mathbb F_5\) and nine over \(\mathbb F_7\). The trace at seven
is therefore \(-1\), so the trace over \(\mathbb F_{49}\) is
\((-1)^2-14=-13\). The two reduction orders are \(6\) and \(63\).
Neither five nor seven divides the order at the other place, so
torsion injects at both. Its order divides \(\gcd(6,63)=3\), and
\(O,(0,\pm4)\) account for all three points.

But \((2,2\sqrt6)\) lies on \(C\) and is outside this list. Its image
under \(\psi\) is \((18,-30\sqrt6)\). The inverse projective map
now gives precisely \eqref{eq:opening-cubic}.

\section{Uniformity in the ground field}\label{sec:uniformity}

There are two different questions about the dependence on \(D\).
Can one dispense with \(D\) for all sufficiently large exponents?
Can one do so for a single polynomial detecting \emph{all} higher
powers? The answers are different.

\subsection{Eliminating the discriminant for large exponents}
The statement in \cite{Asymptotic} and Theorem~1.1 of Jaswal's
preprint \cite{Jaswal} concern a bound depending only on \(d\)
beyond which both normalized coordinates must be roots of unity
over every field of degree at most \(d\). We do not use either
bound. Our aim here is to list the exceptional pairs together with
their exponents throughout the range \(m>(10d+5)/4\).

The key is to apply \eqref{eq:height} over the field generated by
the two coordinates. Its discriminant can be bounded in terms of
their heights, whereas the discriminant of a larger field containing
them need not be so bounded.

\begin{proposition}\label{prop:degree-only}
For \(d\ge1\) put
\[
 k_d=\left\lfloor\frac{10d+5}{4}\right\rfloor+1,\qquad
 B_d^*=4k_d(C_d+6d^2),\qquad M_d^*=32d^2 B_d^* .
\]
There is a computable finite list of all triples \((m,u,v)\) with
\(m\ge k_d\), \(u,v\in\overline{\Q}^{\times}\),
\([\Q(u,v):\Q]\le d\), \(u^m+v^m=1\) and at least one of \(u,v\)
not a root of unity. Each has \(m<M_d^*\).
In particular, in a field of degree at most \(d\) not containing a
primitive cube root, every failing prime exponent is below \(M_d^*\).
\end{proposition}
\begin{proof}
\emph{A generator of controlled height.}
Set \(F=\Q(u,v)\), \(e=[F:\Q]\), \(D_F=|\disc F|\) and
\(H_0=h([u^m:v^m:1])=m h([u:v:1])\), with absolute projective
heights. Select \(0\le c\le\binom e2\) so that
\(\theta=u+cv\) generates \(F\). Indeed, the \(e\) conjugate pairs
are distinct, and each pair of embeddings forbids at most one
integer. At finite places the triangle inequality is ultrametric;
at infinity the loss is at most a factor \(1+c\). Therefore
\[
 h(\theta)\le H_0/m+\log(1+d^2).
\]

\emph{Bounding the field discriminant.}
The generator need not be integral. We claim that nonetheless
\begin{equation}\label{eq:field-discriminant}
 \frac{\log D_F}{e}\le\log e+2(e-1)h(\theta).
\end{equation}
Write its primitive minimal polynomial as
\(f(X)=bX^e+a_1X^{e-1}+\cdots+a_e\), \(b>0\). Along with \(1\),
use the elements
\[
 b\theta^j+a_1\theta^{j-1}+\cdots+a_{j-1}\theta
   =-a_j-a_{j+1}\theta^{-1}-\cdots-a_e\theta^{j-e}
 \qquad(1\le j< e).
\]
They are integral: at each finite place use the expression on the
left if \(|\theta|\le1\), and on the right otherwise. The change of
basis from powers of \(\theta\) has determinant \(b^{e-1}\), so
the discriminant of this full lattice is \(\disc(f)\). Its absolute
value is \(D_F\) times the square of the lattice index. Applying
Hadamard's inequality to the Vandermonde matrix on the conjugates
and using \eqref{eq:higher-mahler} gives
\[
 D_F\le|\disc(f)|\le e^e\exp(2e(e-1)h(\theta)),
\]
as asserted. For \(e=1\) the lattice just has basis \(1\).

\emph{Absorbing the discriminant term.}
We have \(m r_F(u^m)\le3H_0\) by the finite-place count in
Lemma~\ref{lem:higher-height}, and \(H_0\le h(u^m)+\log2\).
Apply \eqref{eq:height} in \(F\) and substitute
\eqref{eq:field-discriminant} to obtain
\[
\begin{aligned}
 \left(1-\frac{10d+5}{4m}\right)H_0
 &\le C_d+\log2+\tfrac54\log d
             +\tfrac52(d-1)\log(1+d^2)\\
 &\le C_d+6d^2 .
\end{aligned}
\]
The contributions to the coefficient of \(H_0/m\) on the right
before rearrangement are \(15/4\) from the radical and at most
\(5(d-1)/2\) from the discriminant. We also used \(C_e\le C_d\)
and \(\log(1+d^2)\le2d\). The coefficient on the left is
increasing in \(m\) and at \(k_d\) is at least \(1/(4k_d)\).
Thus \(H_0\le B_d^*\). Lemma~\ref{lem:positive-height} applied to
the nontorsion coordinate gives \(m<M_d^*\).

\emph{Constructing the list.}
In the construction of \(Q_m\), replace \(B\) by \(B_d^*\) in
the coefficient bound. For \(k_d\le m<M_d^*\) factor each
\(Q_{f,m}\) over \(\Q\). Keep the roots of factors of degree
at most \(d\) and recover their pairs by
Lemma~\ref{lem:higher-descent}. The field of such a root equals
\(\Q(u,v)\): the root is \(u+cv\) and conversely both coordinates
are polynomials in the root over \(\Q\). Discard pairs with both
coordinates roots of unity, and remove duplicates. The torsion
test is finite, for instance by the count in Section~\ref{sec:higher}
applied to all powers of a root of unity with height bound zero.
Conversely \(h(u^m)\le H_0\), so every required pair occurs.
For the last assertion use \(k_d<M_d^*\) and the sixth-root test.
\end{proof}

\subsection{A finite list of fields and its limits}
When all exponents \(m\ge4\) are allowed, a root of \(P_{d,D}\)
has a useful field-theoretic interpretation. It generates a subfield
over which the solution is already defined.

\begin{corollary}[Minimal forbidden fields for higher powers]
\label{cor:minimal-fields}
For any fixed upper bounds on degree and absolute discriminant, one
can compute, up to isomorphism, the fields within those bounds that
admit a nontrivial solution at some exponent \(m\ge4\) but have no
proper subfield admitting one. A field within the bounds passes the
higher-power test precisely if none of the listed fields embeds in it.
\end{corollary}
\begin{proof}
Form the fields defined by the irreducible rational factors of
\(P_{d,D}\) for the upper bounds \(d,D\). Retain the fields within
the bounds, identify isomorphic ones, and discard any containing a
proper copy of another. All embeddings can be tested by factoring
defining polynomials. Each field before discarding has a witness.
Conversely, every failing field within the bounds contains a field
on the initial list, by evaluating at a root. A subfield \(L\) of
\(K\) remains within the bounds by the tower formula
\(|\disc L|^{[K:L]}\mid|\disc K|\). Thus no minimal obstruction is
lost. Solutions persist under embeddings, proving the assertion.
\end{proof}

\begin{proposition}\label{prop:quartic}
No nonzero polynomial in \(\Q[T]\) independent of the discriminant
can detect, by having a root, existence at some exponent \(m\ge4\)
for all quartic number fields.
\end{proposition}
\begin{proof}
Suppose such a polynomial exists. It has no rational root, since
\(\Q(\sqrt2,\sqrt3)\) admits no nontrivial solution at any \(m\ge4\)
by Khawaja and Jarvis \cite{KJ}. Choose an odd prime \(\ell\) unramified
in every one of the finitely many fields generated by its roots.
Set \(a=1+\ell\), choose \(\beta^4=1-a^4\), and let \(K=\Q(\beta)\).
Since \(\ord_\ell(1-a^4)=1\), the polynomial \(X^4-(1-a^4)\) is
Eisenstein at \(\ell\). Thus \(K\) is quartic and fails at exponent
four. If a root of the proposed polynomial lies in \(K\), it generates
a subfield \(F\subseteq K\). The same Eisenstein argument at a prime
of \(F\) above \(\ell\) gives \([K:F]=4\), forcing \(F=\Q\), a
contradiction.
\end{proof}

\subsection*{Conclusion}
The cubic and the higher powers lead to different kinds of finite
evidence. For the cubic, after computing torsion, a single Selmer
order can certify that no further points exist. For higher powers,
the obstruction polynomial records the fields in which both
coordinates occur together. Its construction uses no rank
calculation. Proposition~\ref{prop:degree-only} removes the
discriminant from the large-exponent problem, while
Proposition~\ref{prop:quartic} shows why the same simplification
cannot hold for a single root test covering every \(m\ge4\).
The criterion decides the question for a given field in principle;
an answer for any particular field still requires carrying out the
tests or giving a separate argument.

\appendix
\section{Local points and the two coefficient modules}\label{sec:local}

Let \(K\) be a number field, \(A/K\) an abelian variety and \(v\) a place
of \(K\).  Put
\[
  F=K_v,\qquad F_0=\{a\in F:a\text{ is algebraic over }K\}.
\]
If an \(A\)-torsor \(X/K\) has an \(F\)-point, it has an \(F_0\)-point:
smoothness lets us approximate the given point by points algebraic
over \(K\).  This is the key to comparing two local tests on the class
of \(X\).  Ordinary localization asks for an \(F\)-point.  Restriction
in the \texttt{ShaAV} challenge \cite{ShaAV}, also listed in
\cite{MITBSD}, retains the global geometric points as coefficients
and, as we show below, asks for an \(F_0\)-point.

\subsection{Two kernels in global cohomology}

For a field \(E\) of characteristic zero write
\(G_E=\operatorname{Gal}(\bar E/E)\), with its profinite topology.
For \(E\) over \(K\) put
\[
  H^1(E,A)=H^1_{\mathrm{cts}}(G_E,A(\bar E)).
\]
We give the points the discrete topology.  Their stabilizers are open
since each point is defined over a finite extension of \(E\).
For a profinite group \(G\) and a discrete continuous \(G\)-module \(M\),
we take \(H^1_{\mathrm{cts}}(G,M)\) to be the continuous maps \(c:G\to M\)
satisfying
\[
  c(gh)=c(g)+g c(h)
\]
modulo the maps \(g\mapsto gP-P\), \(P\in M\).

Choose any extension \(i:\bar K\hookrightarrow\bar F\) of
\(K\hookrightarrow F\).  Its image consists of all elements of \(\bar F\)
algebraic over \(K\), since it is algebraically closed and algebraic
over \(K\).  Thus \(G_F\) preserves the image and acts on it through
\[
  \rho_v:G_F\longrightarrow G_K,\qquad \rho_v(s)=i^{-1}s i.
\]
This map is continuous: fixing a finite extension of \(K\) in \(\bar K\)
pulls back to fixing its compositum with \(F\) in \(\bar F\).

Write \(M=A(\bar K)\) and \(M(\rho_v)\) for the same module with this
\(G_F\)-action.  The embedding \(i\) induces an equivariant inclusion
\(j_v:M(\rho_v)\hookrightarrow A(\bar F)\).  The two maps are
\[
  \begin{aligned}
    r_v &: H^1(K,A)\longrightarrow H^1_{\mathrm{cts}}(G_F,M(\rho_v)),
      & [c]&\longmapsto[c\circ\rho_v],\\
    \ell_v &: H^1(K,A)\longrightarrow H^1(F,A),
      & [c]&\longmapsto[j_v\circ c\circ\rho_v].
  \end{aligned}
\]
Restriction \(r_v\) keeps the coefficients, whereas ordinary localization
\(\ell_v\) enlarges them.  For matching lifts,
\(\ell_v=(j_v)_*\circ r_v\), so \(\ker r_v\subseteq\ker\ell_v\).
Intersecting over all places gives
\[
  \Sha_{\mathrm{cmp}}(A/K):=\bigcap_v\ker r_v
  \ \subseteq\ \bigcap_v\ker\ell_v=:\Sha(A/K).
\]
The challenge \cite{ShaAV} asks for finiteness of the subgroup on the
left for every \(K,A\).  The solution starts from the inner theorem
\texttt{SAV.main}, with ordinary local coefficients, and uses this
inclusion to pass from finiteness on the right to finiteness on the left.
For descent we need the reverse implication: finiteness of the subgroup
alone does not imply finiteness of the ambient group.

\begin{proposition}\label{prop:sha}
For every number field \(K\), every abelian variety \(A/K\) and every
place \(v\), one has
\[
  \ker r_v=\ker\ell_v\qquad\text{in }H^1(K,A).
\]
Consequently the theorem
\texttt{SAV.AbVar.\allowbreak finite\_\allowbreak tateShafarevich}
of the solution to \cite{ShaAV}, asserting finiteness of
\(\Sha_{\mathrm{cmp}}(A/K)\), implies finiteness of the ordinary
all-place Tate--Shafarevich group \(\Sha(A/K)\) for every abelian
variety over every number field.
\end{proposition}

Only classes coming from \(H^1(K,A)\) enter this assertion.  We do not
identify the two local cohomology groups.

\subsection{Approximating a local point}

In an \'etale chart we can choose the free coordinates in \(K\) close
to their given values.  We must then solve for the remaining coordinate
in \(F\) while keeping the point in the chart.

\begin{lemma}\label{lem:local-approximation}
If \(X\) is a smooth variety over \(K\), then \(X(F_0)\) is dense in
\(X(F)\) for the topology induced by the absolute value of \(F\).
\end{lemma}

\begin{proof}
Fix \(z\in X(F)\) and a neighborhood of \(z\).  At the image of
\(\operatorname{Spec}F\to X\), smoothness gives an open neighborhood
over \(K\) with an \'etale map to \(\mathbb A^d_K\).  Shrinking it to
a standard \'etale chart \cite[Tags 054L and 02GT]{Stacks}, we have
coordinates \(t=(t_1,\ldots,t_d)\) and \(Y\) with
\[
  f(t,Y)=0,\qquad h(t,Y)\ne 0,
\]
where \(f,h\in K[t,Y]\) and \(f_Y\) is invertible on the chart.
Indeed, the standard presentation may be monic only over a principal
open of the base.  Clear its denominators and include their product
in \(h\); this scales the derivative by a unit on that open.
Write \(z=(a,b)\) and \(B=f_Y(a,b)\ne0\).

For \(t\) close to \(a\) consider \(\Phi_t(Y)=Y-f(t,Y)/B\).
The divided difference
\[
  D(t,Y,Y')=\frac{f(t,Y)-f(t,Y')}{Y-Y'}
\]
is a polynomial, with \(D(a,b,b)=B\).  Fix \(0<q<1\).
By continuity we can choose a closed ball \(D_b\) of radius \(r>0\)
about \(b\) and an open neighborhood \(W\) of \(a\) such that
\[
  |1-D(t,Y,Y')/B|\le q
  \qquad(t\in W,\ Y,Y'\in D_b).
\]
We may take \(W\times D_b\) small enough that \(h\) does not vanish
there and that all chart points in this product belong to the prescribed
neighborhood.  Shrink \(W\) further so that
\(|\Phi_t(b)-b|\le (1-q)r\).  Then \(\Phi_t\) has Lipschitz constant
at most \(q\) on \(D_b\) and maps it into itself, by the triangle
inequality.  Completeness gives a fixed point \(b_t\in D_b\), so
\(f(t,b_t)=0\).  This argument applies to \(\R\), \(\mathbb C\) and
every finite extension of \(\Q_p\).

As \(F\) is the completion of \(K\), choose \(t\in W\cap K^d\)
(with the unique empty tuple if \(d=0\)).  Since \(f_Y(t,b_t)\ne0\),
\(f(t,Y)\) is a nonzero polynomial over \(K\) with root \(b_t\).
Thus \(b_t\in F\) is algebraic over \(K\), hence belongs to \(F_0\).
The pair \((t,b_t)\) is the required \(F_0\)-point.
\end{proof}

\subsection{Local trivializations of a global torsor}

The two fields of definition arise as fixed fields.  Since
\(\bar F^{G_F}=F\), we have
\[
  F_0=F\cap i(\bar K)=i(\bar K)^{G_F}.
\]

\begin{proof}[Proof of Proposition~\ref{prop:sha}]
Let \(c:G_K\to A(\bar K)\) represent a global class.  We first construct
a smooth \(A\)-torsor \(X/K\) and \(x\in X(\bar K)\) with
\[
  g x=x+c(g) \qquad(g\in G_K).
\]
Continuity and \(c(1)=0\) give an open normal subgroup
\(U\subset G_K\) on which \(c\) vanishes.  For \(u\in U\),
\[
  c(gu)=c(g),\qquad u c(g)=c(ug)=c(g),
\]
the last equality by normality.  Thus for the finite Galois extension
\(L=\bar K^U\) the cocycle factors through
\(\operatorname{Gal}(L/K)\) with values in \(A(L)\).

Twist the usual descent datum on \(A_L\) by translation by
\(c(\sigma)\) for each \(\sigma\in\operatorname{Gal}(L/K)\).
In point notation the new action is
\(\sigma\star Q=c(\sigma)+\sigma Q\).  Conjugating a translation by
\(\sigma\) translates by the conjugate point, so the cocycle identity
is exactly the composition law for this datum.  It is effective because
\(A_L\) is projective and \(\operatorname{Spec}L\to\operatorname{Spec}K\)
is finite locally free and surjective \cite[Tag 0CCJ]{Stacks}.
Call the descended variety \(X\).  The identity
\(\sigma\star(Q+P)=(\sigma\star Q)+\sigma P\) descends the action
of \(A\); smoothness and the torsor property hold after the faithfully
flat extension to \(L\), hence over \(K\).  The point corresponding to
the origin under \(X_L\simeq A_L\) gives \(x\) with the stated sign.

Identify \(\bar K\) with its image under \(i\).  Every point of
\(X(\bar K)\) is uniquely of the form \(x-P\) for \(P\in A(\bar K)\).
For \(s\in G_F\) we have
\[
  s(x-P)=x+c(\rho_v(s))-\rho_v(s)P.
\]
Thus \(x-P\) is fixed by \(G_F\) exactly when
\[
  c(\rho_v(s))=\rho_v(s)P-P\qquad(s\in G_F).
\]
The existence of such a \(P\) is the coboundary criterion for
\(r_v[c]=0\).  A fixed point is precisely an \(F_0\)-point: in an
affine \(K\)-open containing its image, all coordinate values must
lie in \(i(\bar K)^{G_F}\).

For ordinary localization we apply the same calculation to
\(j_v\circ c\circ\rho_v\), now allowing \(P\in A(\bar F)\).
The fixed points in \(X(\bar F)\) are the \(F\)-points.  We obtain
\[
  \begin{aligned}
    r_v[c]=0 &\iff X(F_0)\ne\varnothing,\\
    \ell_v[c]=0 &\iff X(F)\ne\varnothing.
  \end{aligned}
\]
The first point condition implies the second by \(F_0\subset F\).
Conversely, since \(X\) is smooth, Lemma~\ref{lem:local-approximation}
gives an \(F_0\)-point whenever there is an \(F\)-point.

Both kernels are independent of the lift \(i\), since \(F_0\) is
intrinsic to \(K\subset F\).  A change of completion model by a
\(K\)-isomorphism carries \(F_0\) to the corresponding subfield and
transports both point tests.  Intersecting the equal kernels over all
places gives \(\Sha_{\mathrm{cmp}}(A/K)=\Sha(A/K)\), proving the
finiteness implication.
\end{proof}

\subsection{Points and places in \texttt{ShaAV}}

An abelian variety \(A/K\) gives an object of the type
\texttt{SAV.AbVar}: it is a proper, geometrically integral group
scheme over \(K\).  Indeed, over an algebraic closure it is smooth
and connected, and the irreducible components of a smooth variety
are disjoint.  Over a field extension \(E/K\) the points in the
challenge are \(K\)-morphisms \(\operatorname{Spec}E\to A\), with the
group law written additively.  Functoriality in \(E\) gives the usual
Galois action on coordinates.

The intersection runs over two families of places. The finite places
are the nonzero prime ideals of \(\mathcal O_K\), indexed by
\texttt{HeightOneSpectrum}. The corresponding field is the adic
completion at that prime. Any embedding of \(K\)
in \(\overline{\Q}_p\) induces a prime above \(p\).  The image lies in
a finite extension of \(\Q_p\), so its closure is complete and realizes
the completion at that prime.

For \texttt{InfinitePlace} the field is the completion for each real
embedding or conjugate pair of nonreal embeddings.  These completions
are respectively \(\R\) and \(\mathbb C\) with the indicated embedding
of \(K\): the image contains \(\Q\), and in the nonreal case also
\(\Q+\Q z\) for some nonreal \(z\).  The two representatives of a
complex place give isomorphic \(K\)-fields by conjugation.

At a complex place both local cohomology groups vanish.  At a real
place both use the group generated by complex conjugation, but the
modules are \(A(i(\bar K))\) and \(A(\mathbb C)\), respectively.
Here \(F_0\) is the field of real algebraic numbers.  The real places
are included in the \(2\)-power descent.

\subsection{Homogeneous cochains and restriction}

To see why the challenge map is \(r_v\), consider the continuous
homogeneous complex of \cite{ShaAV}.  For \(G\) and \(M\) as above,
a homogeneous cocycle is a continuous map \(Z:G^2\to M\), equivariant
for simultaneous left translation, with
\(Z(g,h)+Z(h,k)=Z(g,k)\).  The mutually inverse formulas are
\[
  c(g)=Z(1,g), \qquad Z(g,h)=c(h)-c(g).
\]
The second formula follows by inserting \(1,g,h\) in the cocycle
identity, and equivariance gives \(Z(g,gh)=g c(h)\).  Conversely the
crossed homomorphism identity gives \(c(1)=0\) and equivariance of
the displayed difference.  Continuity here agrees with continuity in
the iterated function spaces by the compact-open exponential law,
since \(G\) is compact Hausdorff.

An equivariant zero-cochain has the form \(g\mapsto gP\); its
differential at \((1,g)\) is \(gP-P\).  The cokernel in topological
modules takes the quotient by the image with the quotient topology,
not by its closure.  Thus the identification on first cohomology is
onto as well as injective.

For its chosen lift \(i\), \texttt{Field.absoluteGaloisGroup.map}
is the homomorphism \(\rho_v\) above.  Precomposing \(Z\) in both
variables by \(\rho_v\) amounts to precomposing \(c\) by \(\rho_v\).
Since the challenge uses the identity on coefficients, its map at
\(v\) is \(r_v\).  The intersection of its kernels over all places
is therefore \(\Sha_{\mathrm{cmp}}(A/K)\), to which
Proposition~\ref{prop:sha} applies.

In particular, for the elliptic curve \(C\) with affine equation
\(y^2=x^3+16\), the comparison assertion gives finiteness of
\(\Sha(C/K)[2^\infty]\), the subgroup killed elementwise by powers
of \(2\).  The stopping argument needs no numerical bound on its order.

\section{Correspondence with the formal statements}\label{sec:formal}

The formal statements and the arithmetic tests in the paper address
the same equation but use different intermediate objects. We specify
the correspondence to distinguish the scope of each result.

\subsection*{Heights}
Equation~\eqref{eq:height} is the specialization at \(n=3\) of the
second assertion of \texttt{AbcInequalityFields.Statement}.
Its proof is \texttt{PublishedStatementProof.\allowbreak theoremProved}
\cite{Height,MITABC}. The normalization is
\(h(a)=\mathtt{logHeight}_1(a)/d\).
The first inequality of Lemma~\ref{lem:higher-height}, before the
integer rounding to \(B\), is \texttt{FermatBound}.
The export checker constructs \texttt{FermatHeight.certified} of
type \texttt{FermatBound} by applying \texttt{FermatHeight.close}
to the height theorem.

\subsection*{The two tests}
In the namespace \texttt{GeneralisedFermat}, the declaration
\texttt{classify} takes \texttt{FermatBound} as input.
Its conclusion, \texttt{Classification}, expresses
\(\mathrm{FLT}(K)\) as the conjunction of the following two predicates.
\begin{enumerate}
\item \texttt{CubicTest} says that on \(Y^2=X^3-432\) every affine
\(K\)-point satisfies \(X=0\) or \(Y=\pm36\). These are the three
possibilities for a zero coordinate in the inverse projective map of
Section~\ref{sec:cubic}. The equivalence is \texttt{cubic\_flt\_iff}.
Corollary~\ref{cor:allcubic} expresses the same exclusion using
\(\Cl(S_K)\).
\item \texttt{HigherTest} uses the finite set \(S=\mathtt{heightBall}(K)\)
with the unrounded height bound of Lemma~\ref{lem:higher-height}.
For \(4\le n\le |S|^2+3\) it tests whether the set of \(n\)-th
powers of nonzero elements of \(S\) is disjoint from its image
under \(x\mapsto1-x\). This is the formulation of
\texttt{higher\_iff}. Its cutoff concerns a witness exponent for a
pair, not a bound on every exponent at which torsion solutions occur.
Proposition~\ref{prop:higher} instead uses the coefficient bound
and the polynomial \(P_{d,D}\).
\end{enumerate}

\subsection*{The two polynomials}
The declaration \texttt{GeneralisedFermat.uniform} also takes
\texttt{FermatBound} as input. In its conclusion
\texttt{UniformClassification}, the polynomial
\(\mathtt{obstruction}(D)\) comes from the finite set of fields
of absolute discriminant at most \(D\) in Hermite's theorem.
It uses minimal polynomials of generators of the fields failing
the finite test. In Section~\ref{sec:higher}, by contrast,
\(P_{d,D}\) comes from the pairs of coordinates themselves.
The two root tests detect the same obstruction on their common
range; the polynomials need not be equal.

\subsection*{Scope}
In the namespace \texttt{FermatCubic}, the lemma
\texttt{map\_equation} gives the affine isogeny identity of
Section~\ref{sec:cubic} for nonzero abscissa. The lemma
\texttt{cube\_from\_abscissas} obtains a cube root of three from
two nonzero abscissas satisfying the comparison identities. This
is a different calculation from the chord and tangent argument in
Lemma~\ref{lem:cubic-nine}. The finiteness result
\cite{ShaAV,MITBSD} is used through Proposition~\ref{prop:sha}.
The class-group identification, construction of \(P_{d,D}\),
height refinements, comparison of local coefficients and proof of
termination are mathematical arguments here. They are not conclusions
of \texttt{classify}.

\bigskip
{\small\raggedright
\noindent\textbf{How to cite:} Sahibzada Allahyar (2026).
\emph{Generalized Fermat's Last Theorem over number fields: an unconditional
criterion via a class group and an obstruction polynomial}. Zenodo.
\href{https://doi.org/10.5281/zenodo.25462163}{\mbox{https://doi.org/10.5281/zenodo.25462163}}\par}
\end{document}